\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\pdftrailerid{}
\input{glyphtounicode}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,left=1.14in,right=1.14in,top=1.1in,bottom=1.07in,
 headheight=23pt,headsep=17pt,footskip=31pt]{geometry}
\usepackage{microtype,booktabs,xcolor,tikz,fancyhdr,enumitem,needspace,titlesec}
\usetikzlibrary{arrows.meta,calc}
\usepackage[unicode,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\definecolor{ink}{HTML}{142F46}
\definecolor{sea}{HTML}{00635F}
\definecolor{line}{HTML}{90AAB2}
\definecolor{rust}{HTML}{9C4024}
\hypersetup{pdftitle={The arithmetic complexity of solving a linear system of equations},
 pdfsubject={Rational circuits, matrix multiplication and tensor geometry},
 pdfkeywords={linear systems, arithmetic complexity, border rank, positive characteristic},
 colorlinks=true,linkcolor=sea,citecolor=rust,urlcolor=sea}
\renewcommand{\headrulewidth}{.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{line}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\Large\bfseries\color{ink}\raggedright}{\textcolor{sea}{\thesection}}{.72em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}\raggedright}{\textcolor{sea}{\thesubsection}}{.65em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .7ex minus .2ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex minus .2ex}{.8ex}
\setlist{leftmargin=1.8em,topsep=.4em,itemsep=.24em,parsep=0pt}
\setlist[itemize]{label=\textcolor{sea}{\textbullet}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\D}{\Delta}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\half}{\tfrac12}
\newcommand{\brk}{\underline{\mathrm R}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\newcommand{\MM}{\mathsf M}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/231fff3d84657fd4e36282e32c099d048bbe6b68/lean/OAI/LinearAlgebra/SpectralBooks/#1.lean}{#2}}
\newcommand{\repo}[2]{\href{https://github.com/roymend/math/blob/531ce5848f22731e32ef81573b185858d5ba792f/#1}{#2}}
\newcommand{\ssfile}[2]{\repo{lean/single-solve/SingleSolve/#1.lean}{#2}}
\newcommand{\pbfile}[2]{\repo{lean/prime-bounds/PrimeBounds/#1.lean}{#2}}
\newcommand{\corn}{\operatorname{vert}}
\newcommand{\prc}[2]{H(#1\,;\,#2)}
\newcommand{\inc}[2]{\D(#1\mid #2)}
\newcommand{\bb}{\mathbf b}
\newcommand{\FV}{\mathcal F}
\newcommand{\Vv}{\mathcal V}
\newcommand{\Jj}{\mathcal J}
\newcommand{\Cc}{\mathcal C}
\newcommand{\Ic}{\mathcal I}
\newcommand{\Front}{\operatorname{front}}
\newcommand{\Back}{\operatorname{back}}
\newcommand{\save}{\operatorname{save}}
\newcommand{\V}{\mathsf V}
\newcommand{\dd}{\mathrm d}
\newcommand{\fA}{\mathsf A}
\newcommand{\fB}{\mathsf B}
\newcommand{\pair}{\mathsf{pair}}
\newcommand{\single}{\mathsf{single}}
\newcommand{\splitc}{\mathsf{split}}
\newcommand{\overF}{\mathbb L}
\newcommand{\cost}{\mathcal H}

\title{The arithmetic complexity of solving a linear system of equations}
\author{}
\date{December 2026}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{title}
\begingroup
\parindent=0pt
{\small\sffamily\bfseries\color{sea}ALGEBRAIC COMPLEXITY\hfill DECEMBER 2026\par}
\vspace{6pt}{\color{sea}\hrule height .75pt}\vspace{16pt}
{\fontsize{24}{27}\selectfont\bfseries\color{ink}\raggedright
The arithmetic complexity of solving\\
a linear system of equations\par}
\endgroup
\renewenvironment{abstract}{\par\vspace{13pt}\noindent
{\sffamily\small\bfseries\color{sea}ABSTRACT}\par\smallskip\noindent}{\par\medskip}
\begin{abstract}
We study the complexity of solving $Ax=b$ for a general $n\times n$ matrix
$A$ and a single right-hand side $b$, in the arithmetic circuit model of
computation. We fully settle the problem over any field of characteristic
$0$, and obtain a nontrivial lower bound in characteristic $p$, but not
a full solution. We allow division and require equality as rational functions.

In characteristic $0$ the arithmetic exponent is $9/4$, even for one
prescribed coordinate of $x$. The same holds for circuits uniform across
all fields. Both proofs of the characteristic-zero lower bound use
OpenAI's geometric border rank bound for matrix multiplication~\cite[Corollary~1.2]{mm}.
One applies Robert Andrews's theorem on determinantal
ideals~\cite[Theorem~3.4]{A} to a circuit denominator. The other extracts
the matrix multiplication tensor from a weighted product of Gaussian
pivots using three blocks.

Over every field, computing one coordinate takes
$\Omega(n^2\log n/(\log\log n)^{3/2})$ multiplications and divisions,
even with free linear combinations whose coefficients have vanishing
first partial derivatives. In characteristic $p$ these include all
$p$-th powers. We extract an ordered matrix product by mixed differentiation
and bound its cost using OpenAI's Euclidean geometry in the asymptotic
spectrum of tensors~\cite{E,L}.
\end{abstract}

\section{Introduction}\label{sec:intro}

How much can we save by solving $Ax=b$ for just one right-hand side?
Given $A^{-1}$, a single matrix--vector product recovers $x$. In the
other direction we can recover $A^{-1}$ by solving the system for each
standard basis vector, at the expense of $n$ calls to the solver.
Even the familiar reduction from matrix multiplication to inversion
illustrates the difficulty. For square blocks $X,B$ one has
\[
 \begin{pmatrix}I&-X&0\\0&I&-B\\0&0&I\end{pmatrix}^{-1}
   =\begin{pmatrix}I&X&XB\\0&I&B\\0&0&I\end{pmatrix}.
\]
One right-hand side supported on the last block exposes only the action of
$XB$ on a vector. A single coordinate reveals still less. There is another
difficulty with using this display as a circuit reduction. Specializing
a rational circuit to the indicated block matrix can make an intermediate
divisor identically zero.

We study the cost of recovering this one coordinate. Our two lower bounds
use different information about a rational computation. In characteristic
zero its denominator suffices. Over an arbitrary field we use the order
in which intermediate values occur, even when a value is used many times.

In characteristic zero, solving for one right-hand side has the same
arithmetic exponent as computing the entire inverse. Indeed, the upper
bound below constructs the inverse, and the lower bound applies even
when the only requested output is $x_1$. Since applying the inverse
takes $O(n^2)$ additional operations, the lower bound also applies
to inversion at the level of exponents.

\clearpage
\subsection{Models and results}\label{sec:models}

Let $K$ be a field. Write $\bb=(b_j)$ for the input column. Its entries
and those of $A=(A_{ij})$ are algebraically independent over $K$. The determinant is
nonzero by specialization to $I$, so $x=A^{-1}\bb$ is well defined in
$\FV^n$, where $\FV=K(A,\bb)$. All logarithms have base two.

A circuit is a straight-line program with arbitrary reuse. Divisors must
be nonzero in $\FV$. Correctness means equality in this field, with no
branching or requirement at a pole. Over finite fields this distinction
matters. For instance $u^p$ and $u$ agree on $\mathbb F_p$ but differ as
formal rational functions.

In the \emph{arithmetic model} inputs and constants in $K$ are free.
Each binary $+,-,\times,/$ gate costs one. For a choice $i=i(n)$ of
coordinate let $s_{K,i}(n)$ and $S_K(n)$ denote the minimum costs for
$x_i$ and $x$, respectively. The exponent of a cost function $C$ is
$\inf\{\tau:C(n)=O(n^\tau)\}$. The infimum need not be attained. In the
\emph{field-uniform} version
one list of gates, output choices and integer constants must work in
every field for a given $n$. Each division must be valid in every
characteristic. No restriction is placed on how the lists vary with $n$.

\begin{theorem}[Arithmetic exponent]\label{th:zero}
For every field $K$ of characteristic zero, every $n\ge6$ and every
prescribed coordinate,
\[
 \frac{\lfloor n/3\rfloor^{9/4}}{18}\le s_{K,i}(n)\le S_K(n)
 \le C_\varepsilon n^{9/4+\varepsilon}\qquad(\varepsilon>0).
\]
The same inequalities hold for the field-uniform costs. In particular
the exponent in all four cases is $9/4$. The upper bound uses the same
circuit over every field, including fields of positive characteristic.
\end{theorem}

For a second cost measure, fix a subfield $C\subseteq\FV$ containing $K$.
Start with the input variables and all members of $C$. Allow $u+a v$ for
available $u,v$ and $a\in C$ at zero cost. Each product or division costs
one. Call these the \emph{charged} operations. We allow the large field
\[
 C_0=\{a\in\FV:\partial a/\partial t=0\text{ for every input variable }t\}.
\]
It is a subfield by the product and quotient rules. Equivalently its
elements have zero first variation in every direction. In characteristic
$p>0$ it contains $\FV^p$, since $\partial_t(u^p)=p u^{p-1}\partial_t u=0$.

\begin{theorem}[Every field]\label{th:main}
There is an absolute $n_0$ such that for every $n\ge n_0$, every field
$K$ and every prescribed $i$, if a program with $C=C_0$ returns $x_i$
using $s$ charged operations, then
\begin{equation}\label{eq:main}
 s\ \ge\ 10^{-18}\frac{n^2\log n}{(\log\log n)^{3/2}} .
\end{equation}
The same bound holds with $C=K$ and for computing the full solution.
\end{theorem}

The field and the program in Theorem~\ref{th:main} may both depend on $n$.
The ratio of the lower bound to $n^2$ tends to infinity, yet the bound is
$n^{2+o(1)}$. Thus the theorem rules out quadratic cost while leaving
room for exponent two. Neither theorem determines the exponent for a
circuit family tailored to one fixed positive characteristic.

\subsection{Two ways to use a denominator}

Clearing the divisions in a size-$s$ arithmetic circuit for $x_i$
produces a polynomial pair $P,Q$ using at most $3s$ multiplications.
The identity $P\det A=Q(\adj(A)\bb)_i$ forces $Q$ to vanish on the
singular locus. We exploit this fact in two ways.

\begin{itemize}
\item A theorem of Andrews \cite[Theorem 3.4]{A} bounds the border
multiplicative complexity of every nonzero member of a determinantal
ideal in characteristic zero. After specializing the right-hand side we
obtain a border-rank bound of $18s$ for matrix multiplication of side
$\lfloor n/4\rfloor$. This already gives the exponent.
\item The direct proof uses two generic changes of basis. They turn the
vanishing of $Q$ into a positive exponent in \emph{each} diagonal variable.
A weighted substitution isolates a product of pivots. A cyclic
three-block matrix then realizes the tensor of side $\lfloor n/3\rfloor$
with the same bound $18s$.
\end{itemize}

Both proofs use the matrix multiplication lower bound of OpenAI
\cite{mm}. The direct proof is related to the extraction of products of
minors by Andrews and Forbes \cite[Proposition 3.5]{AF}. It uses only
triangular matrix identities for this step. The passage to a border
decomposition also avoids any dependence on the degree of $Q$.

\subsection{What survives in positive characteristic}

The direct proof rescales rows by inverses of positive integers. For a
denominator $(\det A)^p$ all the required integers can vanish in $K$.
We therefore return to the rational program before clearing divisions.
The identity
\[
                 \frac{\partial x_i}{\partial A_{aj}}
                 =-x_j(A^{-1})_{ia}
\]
shows that the gradient of a single answer encodes the entire solution.
After reverse differentiation in the sense of Baur and Strassen
\cite{B}, forward differentiation in $\bb$ gives a linear computation
of the rows of $A^{-1}$.

The critical resource in this computation is a list of scalar
multiplications of vectors. Divide the list, read backwards, into
intervals. For each interval choose matrix directions that annihilate
the first variations of the weights used there. We make all the choices
in the same generic basis. A mixed variation of the inverse then reads
out an ordered product in disjoint blocks. It has a unique surviving
order, so no factorial has to be inverted.

Applying the product rule to the program gives a sum over paths, which
could have exponential size. We stop expanding each contribution at one
of a prescribed collection of cuts of the product. The factors at a
fixed cut can be collected by gate and operand, even across repeated
uses. An estimate for this decomposition in the asymptotic spectrum of
tensors gives the growth in~\eqref{eq:main}. The construction extends
OpenAI's spectral book argument \cite{E,L} by attaching a sheet to a
specified flat while preserving all prices in the old space.

\paragraph{Plan of the paper.}
Section~\ref{sec:upper} proves the common upper bound.
Sections~\ref{sec:den} and~\ref{sec:piv} give the two characteristic-zero
arguments. The proof over every field starts afresh in
Section~\ref{sec:word}. Sections~\ref{sec:diff}--\ref{sec:stop} carry out
the circuit reduction, Sections~\ref{sec:price}--\ref{sec:centers}
establish the tensor estimate and Section~\ref{sec:parameters} balances
the parameters. Appendix~\ref{app:sheet} proves the geometric ingredients.
Appendix~\ref{app:lean} identifies the formal statements and the scope of
the verification.

\clearpage
\section{An upper bound uniform across fields}\label{sec:upper}

Let $\MM_m$ denote the coefficient tensor of $\tr(ZXB)$ in three
$m\times m$ matrices. Up to a transpose this is the matrix multiplication
tensor. Its rank is the least number of products of three linear forms,
one in each group, summing to the trilinear form. Its geometric border
rank $\brk(\MM_m)$ is the least $r$ such that it lies in the Zariski
closure of the rank-at-most-$r$ tensors over the algebraic closure.
We use two results of OpenAI.
\begin{enumerate}
\item Over every field, for $m\ge2$,
\begin{equation}\label{external}
                        \brk(\MM_m)\ge m^{9/4}.
\end{equation}
Indeed, geometric border rank dominates asymptotic rank,
which equals $m^{9/4}$ by \cite[Theorem 1.1 and Corollary 1.2]{mm}.
\item For each $\varepsilon>0$, matrix multiplication of side $m\ge1$
has division-free circuits over $\mathbb Z$ of arithmetic size at most
$c_\varepsilon m^{9/4+\varepsilon}$. Take an admissible exponent below
$9/4+\varepsilon$ in the integral exponent theorem \cite{ring}. The
resulting polynomial identities hold over every field.
\end{enumerate}

\begin{proposition}\label{prop:upper}
There is a field-uniform circuit for the full solution with
$O_\varepsilon(n^{9/4+\varepsilon})$ arithmetic gates for each
$\varepsilon>0$.
\end{proposition}
\begin{proof}
We give the block inversion argument \cite{strassen} with explicit
control of the divisions. Work in the localization of
$\mathbb Z[A,\bb]$ at the multiplicative set of polynomials taking
value $1$ at $(I,0)$. Evaluation there extends to a homomorphism
$\rho$ into $\mathbb Z$. If $\rho(u/v)=1$, then $u$ as well as $v$
takes value $1$, so the fraction is a unit. Every denominator in this
localization stays nonzero as a polynomial over every field.

Pad $A$ by an identity block to the next power of two. We invert
any such matrix whose image under $\rho$ is the identity. For side
one, use a single division. Otherwise split into equal blocks and put
\[
 Y=\begin{pmatrix}B&C\\D&E\end{pmatrix},\qquad
 R=B^{-1},\quad U=RC,\quad V=DR,\quad T=(E-DU)^{-1}.
\]
The matrices $B$ and $E-DU$ both specialize to the identity, so the
two recursive calls are valid. The result is
\[
 \begin{pmatrix}R+UTV&-UT\\-TV&T\end{pmatrix}.
\]
Multiplication on the left by $Y$ gives top blocks $I,0$ by $BU=C$
and bottom blocks $V-(E-DU)TV=0$ and $(E-DU)T=I$.

For $t=9/4+\varepsilon$ the gate count for inversion satisfies
\[
 I(2m)\le2 I(m)+6c_\varepsilon m^t+4m^2.
\]
Indeed one computes $U,V,DU$, then $-UT,-TV$ and $(-UT)V$, using
four matrix subtractions, two of them from zero. Summing over the
levels gives $O_\varepsilon(n^t)$ since the ratio $2^{1-t}$ is less
than one and the padded size is below $2n$. Apply the leading
$n\times n$ block to $\bb$ in $O(n^2)$ more gates. Equivalently,
multiply by a matrix with every column equal to $\bb$, as in the
formal proof. Both choices are within the stated bound. Every division
inverts a scalar with image $1$ under $\rho$, so the same gates work
in $K(A,\bb)$ for every $K$.
\end{proof}

\section{From a denominator to a determinantal ideal}\label{sec:den}

We now assume $\operatorname{char} K=0$. Let $s$ be the total arithmetic
gate count of a circuit computing $x_\iota$ for some $\iota\in[n]$,
where $[n]=\{1,\ldots,n\}$. The following step is common to both proofs.
It also explains why we count additions in this part of the paper.

\begin{lemma}[Clearing divisions]\label{clear}
There are polynomials $P,Q\in K[A,\bb]$ with $Q\ne0$ and
\begin{equation}\label{cramer}
 P\det A=Q\,(\adj(A)\bb)_\iota .
\end{equation}
A single division-free circuit computes them with at most $3s$
multiplications, allowing arbitrary affine operations for free.
\end{lemma}
\begin{proof}
Represent each input or constant $u$ by $(u,1)$. For gates on two
fractions represented by $(u,v),(w,z)$ use
\[
 (uz\pm wv,vz),\qquad (uw,vz),\qquad (uz,vw)
\]
for addition or subtraction, multiplication, and division, respectively.
For a division $w\ne0$ because the divisor $w/z$ is nonzero. Thus every
new denominator is nonzero. Forming each pair just once costs at most
three products per gate. The output satisfies $P=x_\iota Q$, giving
\eqref{cramer} by the adjugate formula.
\end{proof}

\subsection{The route through Andrews's theorem}\label{sec:andrews}

Let $I_r(A)$ be the ideal of $K[A]$ generated by the $r\times r$
minors of the generic matrix. We need the following consequence of
Andrews's theorem \cite[Theorem 3.4]{A}. If $4m\le n$ and a nonzero
$f\in I_{4m}(A)$ is computed with $u$ multiplications and free affine
operations, then
\begin{equation}\label{andrews}
                         \brk(\MM_m)\le 6u .
\end{equation}

Andrews bounds the border multiplicative complexity of $f$ from
below by one sixth of the border rank of matrix multiplication of
side $m$. The former is at most $u$, since every exact circuit gives a
constant approximation. The border rank in \cite{A} allows
rank-one terms over $K(\epsilon)$ whose sum is regular at zero and
specializes to the target. Such an approximation of length $r$ implies
geometric border rank at most $r$. Indeed, compose any polynomial over
$\overline K$ vanishing on the rank-at-most-$r$ locus with the sum.
The resulting rational function vanishes for every parameter in $K$
away from finitely many poles. As $K$ is infinite it vanishes identically,
and its value at zero is zero. A transpose of the final factor only
permutes coordinates. This proves that the bound in \cite{A} implies
\eqref{andrews} in our conventions.

\begin{lemma}\label{lem:divisor}
The polynomial $Q$ of Lemma~\ref{clear} is divisible by $\det A$.
There exists $\beta\in K^n$ such that $Q(A,\beta)$ is nonzero and
belongs to $I_r(A)$ for every $1\le r\le n$.
\end{lemma}
\begin{proof}
Recall why the generic determinant is irreducible. It is homogeneous
of degree one in each row and each column. In a factorization both
factors must be homogeneous in each such grading, since the smallest
and largest degrees of nonzero components both add under products in
a domain. Each row, and each column, therefore belongs to exactly one
factor, the one having degree one in it. If both factors were nonconstant,
take a row belonging to the first and a column belonging to the second.
Neither factor could involve the entry at their intersection. But a
permutation monomial of the determinant uses that entry. This proves
irreducibility, which is unchanged by adjoining the variables $\bb$.

The polynomial $(\adj(A)\bb)_\iota$ is nonzero by evaluation at $A=I$
and has matrix degree $n-1$. It is therefore coprime to $\det A$.
Unique factorization and \eqref{cramer} imply $\det A\mid Q$.
Choose a nonzero coefficient of $Q$ as a polynomial in the entries of
$A$. This coefficient, a polynomial in $\bb$, is nonzero at some
$\beta\in K^n$ since $K$ is infinite. Specialize to this $\beta$.
Expansion along any fixed $r$ rows expresses $\det A$ as a sum of
$r$-minors times signed complementary minors, which proves the ideal
membership.
\end{proof}

Apply \eqref{andrews} to this specialized denominator. Its circuit
still has at most $3s$ products. Thus for $m=\lfloor n/4\rfloor\ge2$,
\begin{equation}\label{eq:quarter}
              m^{9/4}\le\brk(\MM_m)\le18s .
\end{equation}
Together with Proposition~\ref{prop:upper}, this proves the exponent
assertion in characteristic zero. Applying the lower bound over
$\mathbb Q$ gives the field-uniform exponent as well. This proof uses
only the specialization of a polynomial circuit, so no issue with poles
arises. The factor four in \eqref{eq:quarter} comes from the size of
the minors in Andrews's theorem. The next proof uses the same
polynomial pair but extracts a larger tensor directly, without
\eqref{andrews} or Lemma~\ref{lem:divisor}.

\section{The direct three-block proof}\label{sec:piv}

\begin{proposition}\label{prop:third}
Over a field of characteristic zero, a size-$s$ arithmetic circuit
computing $x_\iota$ gives $\brk(\MM_m)\le18s$ whenever $1\le3m\le n$.
\end{proposition}

The argument has two steps. We identify a limit of the denominator
using triangular matrices. We then evaluate its trilinear part in a
small algebra. The following observation accounts for the factor six.

\begin{lemma}[Cubic extraction]\label{cubic}
If a scalar polynomial in three variable groups is computed by $r$
multiplications and free affine operations, its part of multidegree
$(1,1,1)$ has tensor rank at most $6r$.
\end{lemma}
\begin{proof}
For multiplication gate $j$ with parents $g,h$, let $q_j=g_1 h_1$,
where subscripts denote homogeneous parts by total degree. At every
wire after gate $j$, using only gates through $j$, its quadratic part
is a scalar linear combination of the $q_k$ for $k\le j$, and its cubic
part has the form $\sum_{k\le j} q_k L_k$ with linear forms $L_k$.
Both assertions start with zero and are preserved by affine operations.
For products use
\[
 (gh)_2=g_0h_2+g_1h_1+g_2h_0,\qquad
 (gh)_3=g_0h_3+g_1h_2+g_2h_1+g_3h_0 .
\]
In particular all uses of the same $q_k$ collect into one linear form.
Each product of three linear forms contributes at most six terms of
multidegree $(1,1,1)$, indexed by the permutations of the groups.
\end{proof}

Here is how we will use Lemma~\ref{cubic}. We need only a family of
affine substitutions into $Q$ and a scalar normalization, both depending
on a nonzero parameter $t$. If the trilinear coefficients extend to
$t=0$, the tensor at zero has border rank at most $18s$. The rest of
the polynomial need not have a limit. This distinction lets us work
with individual coefficients in a small quotient ring.

\clearpage
\subsection{A pole in each diagonal variable}

Take the polynomials $P,Q$ from Lemma~\ref{clear}. With $G,N$
independent generic $n\times n$ matrices, expand
\begin{equation}\label{exp}
 Q(G\diag(z_1,\ldots,z_n)N,\bb)=
    \sum_{\alpha\in\mathcal S}c_\alpha(G,N,\bb)\,z^\alpha .
\end{equation}
The support $\mathcal S$ consists of exponents with nonzero polynomial
coefficient in $G,N,\bb$. It is nonempty since setting all $z_j=1$
and $N=I$ recovers $Q(G,\bb)$.

\begin{lemma}\label{pole}
Every $\alpha\in\mathcal S$ satisfies $\alpha_j\ge1$ for all $j$.
\end{lemma}
\begin{proof}
Substitute $A=G\diag(z)N$ into \eqref{cramer} and put $z_j=0$.
The determinant vanishes. But $(\adj(A)\bb)_\iota$ remains a nonzero
polynomial. To see this, take $G=I$, every other $z_k=1$, $N$ the
permutation swapping $\iota,j$ (the identity if $\iota=j$), and $\bb$
the all-ones vector. Then $\adj(\diag(z))$ is the matrix unit $e_{jj}$,
so the indicated coordinate is $\det(N)(N^{-1})_{\iota j}=\pm1$.
We used $\adj(AB)=\adj(B)\adj(A)$, obtained for generic matrices by
the inverse formula and hence valid by polynomial specialization.
The remaining polynomial ring is a domain. Thus $Q$ vanishes after
$z_j=0$, which proves the assertion by coefficient comparison.
\end{proof}

\subsection{Isolating a product of pivots}

Choose strictly increasing positive integers $h_1,\ldots,h_n$ such
that $\alpha\mapsto h\cdot\alpha$ is injective on $\mathcal S$.
Take powers of a base exceeding every digit of every vector in the
support. Let $a$ be the unique minimizer, and set
$D=\diag(t^{h_1},\ldots,t^{h_n})$.

\begin{lemma}\label{flag}
Let $Y=L\diag(\gamma_1,\ldots,\gamma_n)U$, with $L$ unit lower
triangular and $U$ unit upper triangular. Their entries and the
$\gamma_j$ may lie in any commutative $K$-algebra independent of $t$.
Then $t^{-2h\cdot a}Q(GDYDN,\bb)$ is polynomial in $t$, and
\begin{equation}\label{limit}
 \left.t^{-2h\cdot a}Q(GDYDN,\bb)\right|_{t=0}
   =c_a(G,N,\bb)\prod_{j=1}^n\gamma_j^{a_j}.
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{exp} replace
\[
 G\mapsto G(DLD^{-1}),\quad
 N\mapsto(D^{-1}UD)N,\quad z_j\mapsto t^{2h_j}\gamma_j.
\]
These substitutions give $GDYDN$. In the first conjugate the entry
strictly below the diagonal at $(i,j)$ gains $t^{h_i-h_j}$, and in
the second an entry strictly above gains $t^{h_j-h_i}$. Thus both
are polynomial and equal the identity at zero. Coefficients that
vanished identically before substitution still vanish. Each remaining
term after normalization contains
$t^{2(h\cdot\alpha-h\cdot a)}$, so only $\alpha=a$ survives.
\end{proof}

Fix values of $G,N,\bb$ in $K$ for which $c=c_a(G,N,\bb)\ne0$.
This is possible over the infinite field $K$. The specialization is
made once for the entire tensor.

\subsection{A cyclic test of the trilinear coefficients}

Use three successive blocks of size $m$, with an additional identity
block of size $n-3m$ suppressed in the display. Put
\[
 Y=\begin{pmatrix}I&X&0\\0&I&B\\ Z&0&I\end{pmatrix},
 \qquad H_t=c^{-1}t^{-2h\cdot a}Q(GDYDN,\bb).
\]
Use a common row scaling on the third input block, multiplying row $r$
by $\lambda_r=(a_{2m+r}\cdot1_K)^{-1}$. This is possible by
Lemma~\ref{pole} and characteristic zero. For each $t\ne0$ the
substitution, with this scaling, is affine in the three groups of
variables. Hence the trilinear part has rank at most $6\cdot3s$ by
Lemmas~\ref{clear} and~\ref{cubic}. To prove Proposition~\ref{prop:third}
we compute its value at $t=0$.

Work one entry at a time in $E=K[u,v,w]/(u^2,v^2,w^2)$. For fixed
positions $(i,j),(k,\ell),(r,d)$ set
\[
          X=u e_{ij},\qquad B=v e_{k\ell},\qquad Z=\lambda_r w e_{rd}.
\]
Taking the coefficient of $uvw$ gives precisely that tensor entry with
the common row scaling. Regard $X,B,Z$ also as $n$-square matrices
supported in their respective off-diagonal blocks and set
\[
 L=I+Z-ZX,\qquad U=I+X+B,\qquad W=ZXB .
\]
Their supports give
$LU=Y-W$, $LW=W$ and $WU=W$. In the third diagonal block $W$ is
zero unless $d=i$ and $j=k$. When both equalities hold its only
possible nonzero entry is $\lambda_r uvw$ at $(r,\ell)$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\foreach \x/\lbl in {0/i,3.45/{j=k},6.9/{\ell=r},10.35/{d=i}}{
 \fill[ink] (\x,0) circle(1.9pt);
 \node[below=3pt] at (\x,0) {$\lbl$};
}
\foreach \x/\y/\lbl/\col in {0/3.45/{u}/sea,3.45/6.9/{v}/sea,6.9/10.35/{\lambda_r w}/rust}{
 \draw[->,\col,thick,shorten <=4pt,shorten >=4pt] (\x,0)--(\y,0) node[midway,above=2pt] {$\lbl$};
}
\end{tikzpicture}

{\small A closed path contributes to the trace. The last weight cancels the pivot exponent.}
\end{center}

If $W$ is strictly below the diagonal, then $Y=(L+W)U$. If it is
strictly above, $Y=L(U+W)$. In both cases every pivot is one,
just as for $W=0$. For a nonzero diagonal entry we have
$Y=L(I+W)U$. Only pivot $2m+r$ changes, and
\[
 (1+\lambda_r uvw)^{a_{2m+r}}
 =1+a_{2m+r}\lambda_r uvw=1+uvw .
\]
By \eqref{limit} of Lemma~\ref{flag}, the tested $uvw$ coefficient is a polynomial
in $t$ and its value at zero is
$\mathbf1_{j=k}\mathbf1_{\ell=r}\mathbf1_{d=i}$. These entries
assemble into $\MM_m$. Only the coefficient tests used the triangular
factorizations. The rank bound at nonzero $t$ came from the same
affine substitution for all entries.

Thus the trilinear tensors form a polynomial family of rank at most
$18s$ for every $t\ne0$ in $K$. Every polynomial over $\overline K$ vanishing on tensors of
such rank vanishes identically along this family and in particular
at zero. This proves Proposition~\ref{prop:third}.

\begin{proof}[Conclusion of Theorem~\ref{th:zero}]
Take $m=\lfloor n/3\rfloor$. For $n\ge6$ we have $m\ge2$, so
\eqref{external} and Proposition~\ref{prop:third} give the stated
lower bound. The full solution includes the chosen coordinate.
Specializing any field-uniform circuit to $\mathbb Q$ gives the
same lower bound. Proposition~\ref{prop:upper} supplies the upper bound
for every $\varepsilon>0$. Since $\lfloor n/3\rfloor\ge n/6$ for $n\ge6$,
the lower bound excludes every exponent below $9/4$.
\end{proof}

\paragraph{The characteristic obstruction.}
Even the canonical fraction with denominator $\det A$ may be
rewritten by multiplying both parts by $(\det A)^{p-1}$. The new
denominator $(\det A)^p$ has diagonal exponents all equal to $p$ in
\eqref{exp}. Positivity of these exponents cannot justify the row
scaling in characteristic $p$. Nor is Andrews's theorem stated in
that characteristic. Cancelling the extra determinant factors in a polynomial identity
would leave us needing a small circuit for the reduced denominator.
Instead, the next argument works with the original rational program
and charges only its products and divisions.

\clearpage
\section{An ordered matrix product and its cuts}\label{sec:word}

We return to an arbitrary field $K$. From here on $s$ counts only
multiplications and divisions, and the coefficient field is $C_0$.
We will encode a matrix product by a tensor of equalities. A small
solver gives this tensor a decomposition with few labels. Each label
can occur at several of the allowed partitions of the indices. We
specify those partitions first so that the algebraic and geometric
arguments can be read separately.

Fix integers $m,k\ge1$, put $d=2k+1$, $D=d+1$, and order the set $\Jj$ of $d$ slots as
\begin{equation}\label{eq:word}
  \fA_0,\ \fB_0,\ \fA_1,\ \fB_1,\ \ldots,\ \fB_{k-1},\ \fA_k .
\end{equation}
Their positions $\sigma(i)$ start at zero. Slot $i$ has two indices, a row and a
column, called its legs. There is an initial leg and a terminal leg. All $2D$
legs take values in $[m]=\{1,\ldots,m\}$. Join the initial leg to the first row,
each column to the following row, and the last column to the terminal leg. These
$D$ pairs are the wires. For a leg assignment $\ell$ let $W(\ell)$ equal one if
both ends of every wire agree and zero otherwise. Equivalently, with $a,b$ the
exterior indices and $r_j,c_j$ the two legs in position $j$,
\[
 W(\ell)=[a=r_0]\left(\prod_{j=0}^{d-2}[c_j=r_{j+1}]\right)[c_{d-1}=b].
\]
Here brackets are indicators. These are the coefficients of the ordered product
of $d$ matrices between the two exterior indices.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\foreach \i/\lab in {0/{\fA_0},1/{\fB_0},2/{\fA_1},3/{\fB_1},4/{\fA_2}} {
 \pgfmathsetmacro{\x}{1.95*\i}
 \ifodd\i\def\mycol{rust}\else\def\mycol{sea}\fi
 \draw[rounded corners=2pt,\mycol,fill=\mycol!5] (\x-.57,-.36) rectangle (\x+.57,.36);
 \node[\mycol] at (\x,0) {$\lab$};
 \foreach \a in {-.57,.57} \fill[\mycol] (\x+\a,0) circle (1.65pt);
}
\foreach \i in {0,...,3} \draw[ink,thick] (1.95*\i+.57,0)--(1.95*\i+1.38,0);
\draw[ink,thick] (-1.38,0) node[left] {initial}--(-.57,0) (8.37,0)--(9.18,0) node[right] {terminal};
\foreach \a in {-1.38,9.18} \fill[ink] (\a,0) circle(1.65pt);
\foreach \i in {0,...,5} \node[ink,font=\scriptsize] at (1.95*\i-.975,.22) {$\i$};
\end{tikzpicture}

{\small The word for $k=2$. The six numbered wires will each have length two.}
\end{center}

For $P\subseteq\Jj$ write $L(P)$ for all its legs and $L(i)=L(\{i\})$. Adjoin
the initial leg to $L(P)$ to form $\Front(P)$, or the terminal leg to form
$\Back(P)$. Complements are taken in the set of slots or the set of legs as
appropriate. A cut $c$ specifies three disjoint sets of legs $a_c,b_c,c_c$
covering all legs. We use the following cuts.
\begin{center}
\small
\begin{tabular}{@{}l l l l@{}}
\toprule
Cut & $a_c$ & $b_c$ & $c_c$\\
\midrule
$\pair(i,j)$, $i\ne j$ & $L(i)$ & $L(j)$ & $L(\{i,j\})^c$\\
$\single(P,i)$, $i\notin P$ & $L(i)$ & $\Back((P\cup\{i\})^c)$ & $\Front(P)$\\
$\splitc(P)$ & $\varnothing$ & $\Back(P^c)$ & $\Front(P)$\\
\bottomrule
\end{tabular}
\end{center}

To decide which cuts to keep, give each leg an integer vector in
$\mathbb Z^{k+1}$ with standard basis $\delta_0,\ldots,\delta_k$. Use
$-\delta_0,-\delta_k$ for the exterior legs, $\delta_i$ for both legs of $\fA_i$,
and $-\delta_j,-\delta_{j+1}$ in that order for $\fB_j$. Ends of a wire have
opposite vectors. Write $\mu(U)$ for the sum on a leg set $U$, and
$t(c)=\sum_i c_i$ for the total of an integer vector.

\begin{definition}\label{def:legal}
A pair of distinct slots is legal. A split is legal when $t(\mu(\Front(P)))=-5$.
A single is legal when $i=\fA_r\notin P$ and
\[
             c=\mu(\Front(P))+\delta_r\ne0,\qquad
             t(c)\in\{-2,0,2\}.
\]
\end{definition}

Here is the particular collection $\Cc$ we use. Include all pairs of distinct
slots. Form $P$ from the empty set or a prefix through some $\fA_i$, adjoining
up to two arbitrary $\fB$ slots. For each such $P$, try $\single(P,\fA_i)$ for
each $\fA_i$ and $\splitc(P\cup\{\fB_j\})$ for each $\fB_j$. Keep just the legal
cuts. This gives
\begin{equation}\label{eq:menu}
    1\le|\Cc|\le d^2+(k+2)(k+1)^2 d\le D^4
\end{equation}
by encoding a prefix and two optional extra slots, then one further slot.

The vector of a leg records which direction it will have in a geometric
placement. For now, the important point is that advancing a prefix through a
slot of type $\fA$ adds two to the total, and advancing it through a slot of
type $\fB$ subtracts two. This bookkeeping will control where to stop
differentiating.

For a finite label set $\Ic$, a decomposition means
\begin{equation}\label{eq:expand}
 W(\ell)=\sum_{c\in\Cc}\ \sum_{\alpha\in\Ic}
        X_{c\alpha}(\ell|_{a_c})\,Y_{c\alpha}(\ell|_{b_c})\,Z_{c\alpha}(\ell|_{c_c}),
\end{equation}
where $\ell$ assigns a value to each leg. Factors are arbitrary functions on the
indicated legs. We prove the following two bounds.

\begin{proposition}[From a circuit to the word]\label{prop:word}
Let $r,u,m$ be positive integers satisfying
\[
    2r+Dm\le n,\qquad u<r^2,\qquad 6s+2n\le d u .
\]
A program as in Theorem~\ref{th:main} gives \eqref{eq:expand} over an extension
of $\FV$, with $1\le|\Cc|\le D^4$, all cuts legal, and $|\Ic|\le12s+4n$.
\end{proposition}

\begin{proposition}[Cost of the word]\label{prop:cost}
Suppose \eqref{eq:expand} holds over any field for the collection $\Cc$ just
defined. Let $h\ge1$ be an integer with $2D\le2^h$. For a real number
$R\ge2\log m$ satisfying $|\Ic|\le2^R$ one has
\begin{equation}\label{eq:cost}
     \frac{\log m}{10^{10}D}
          \le 3(R-2\log m) + 4h(3\sqrt{2h}+1).
\end{equation}
\end{proposition}

The proof of Proposition~\ref{prop:word} occupies
Sections~\ref{sec:diff}--\ref{sec:stop}. The factor $D^{-1}$ in
Proposition~\ref{prop:cost} will come from moving groups of legs a distance of
order $D^{-1}$. The term of order $h^{3/2}$ pays for summing over the cuts.

\section{Differentiating the program}\label{sec:diff}

Write $J_{ij}=\partial x_i/\partial b_j$. Differentiating $A x=\bb$ gives $AJ=I$,
so $J=A^{-1}$ and $JA=I$. Differentiating in a matrix entry gives
\begin{equation}\label{eq:reverse}
               \frac{\partial x_i}{\partial A_{aj}}=-x_j J_{ia}.
\end{equation}

\begin{lemma}\label{lem:reverse}
From the given program one can compute all $x_j$ at cost at most $3s+n$.
\end{lemma}
\begin{proof}
We recall the reverse accumulation argument of Baur and Strassen \cite{B},
including the division count for our coefficients. Run the original program.
Maintain an expression for $\dd x_i$ as a sum of $\lambda\,\dd z$ with $\lambda$
available and $z$ in the portion of the program still to be traversed. Starting
with $1\,\dd x_i$, process gates in reverse order. Collect all contributions to
the current $z$ by addition. For $z=u+av$ the substitution is free since
$\dd a=0$. For $z=uv$ form $\lambda v,\lambda u$, and for $z=u/v$ form
$\lambda/v,-(\lambda/v)z$. Thus each charged gate costs at most two further
operations. On reaching the inputs, collect the coefficients of each input
differential, discarding differentials of free coefficients. This computes all
first partials at total cost at most $3s$.

Choose $a$ with $J_{ia}\ne0$, which exists since $JA=I$. Use \eqref{eq:reverse}
and $n$ divisions by this entry. The choice of $a$ is made for the rational
functions, with no test at run time.
\end{proof}

\begin{lemma}\label{lem:network}
There are two computations over $\FV$.
\begin{enumerate}
\item A scalar program of cost $p\le6s+2n$ makes a set of weights available.
\item A vector computation starts with the zero vector and the standard basis of
$\FV^n$. It uses free linear combinations over $C_0$ and $q\le6s+2n$ steps
$v\mapsto a v$ with available weights $a$. Its values include every row of $J$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:reverse} and propagate the vector of partials with respect to
$\bb$ forward. The product rule uses two weighted steps. For $z=u/v$ propagate
$(\dd u-z\,\dd v)/v$, using the weights $z$ and $1/v$. Recording the original
scalar program and forming the extra reciprocal at each quotient at most doubles
its cost. The vector computation retains every earlier vector.
\end{proof}

Let $w$ be the list of the $q$ pairs $(a,v)$ of weight and vector operand, in
order from last operation to first. Number the occurrences from zero. The
interval number of occurrence $\nu$ is $\lfloor\nu/u\rfloor$, which is less than
$d$ under Proposition~\ref{prop:word}. Thus each slot of \eqref{eq:word} has at
most $u$ occurrences assigned to it. The weight computations are joint, and an
occurrence refers to its own vector operand. Neither the list nor the partition
requires a bound on how often a particular weight occurs.

\section{A common frame for all intervals}\label{sec:frame}

Pass to the rational function field $\overF=\FV(g)$ in the entries of an
independent generic invertible $n\times n$ matrix $g$. Choose disjoint sets
$B,C$ of $r$ coordinates each, and disjoint blocks $I_0,\ldots,I_d$ of $m$
coordinates each outside $B\cup C$. For an $n\times n$ matrix $L$ over $\overF$
write
\[
                         \mathcal D(L)=A g L g^{-1}.
\]
Here $C$ denotes a coordinate set.

\begin{lemma}[Lifting a matrix unit]\label{lem:lift}
Let $\lambda_1,\ldots,\lambda_e$ be linear forms on matrices over $\FV$,
extended to $\overF$, with $e<r^2$. For $p,q$ outside $B\cup C$ there is a
matrix $L$ such that all $\lambda_j(\mathcal D(L))=0$ and
\begin{equation}\label{eq:lift}
          L_{ab}=(E_{pq})_{ab}\qquad(a\notin B,\ b\notin C).
\end{equation}
The same frame $g$ works for every family of forms defined over $\FV$.
\end{lemma}
\begin{proof}
Call a matrix good if it satisfies the homogeneous equations. Restrict to
matrices supported on $B\times C$. The $r^2$ entries outnumber the equations, so
there is a good $U$ there with $U_{ij}\ne0$ for some $i\in B,j\in C$.

For a matrix $S$ with entries in $\FV$ let $\partial_S$ be differentiation over
$\FV$ with $\partial_S g=gS$. It is the sum of the coordinate partials in the
entries of $g$, weighted by the corresponding entries of $gS$. It acts entrywise
on matrices. Put
\[
           T_S U=\partial_S U+S U-U S .
\]
Then $\partial_S \mathcal D(U)=\mathcal D(T_S U)$ by differentiating
$g g^{-1}=I$. Since each $\lambda_j$ has coefficients in $\FV$, the matrix
$T_SU$ is good. This is the reason for using a variable frame.

Take $V=T_{E_{pi}}U$. Every column of $V$ outside $C$ vanishes, since column $p$
of $U$ is zero. For $a\notin B$ one has $V_{aj}=[a=p]U_{ij}$, where brackets
denote indicators. For $a\notin B,b\notin C$ we therefore have
\[
       (T_{E_{jq}}V)_{ab}=-[a=p][b=q]U_{ij}.
\]
Divide by $-U_{ij}$. This is valid in every characteristic.
\end{proof}

For each slot $i$ use the forms
\[
              H\longmapsto
              \sum_{a,b} H_{ab}\,\frac{\partial z}{\partial A_{ab}}
\]
for the weights $z$ occurring in interval $\sigma(i)$. Pad with zero forms if
necessary. For every choice of the two legs of $i$ use Lemma~\ref{lem:lift} with
$p$ the chosen row in $I_{\sigma(i)}$ and $q$ the chosen column in
$I_{\sigma(i)+1}$. Denote the resulting matrix by $L_i$. It depends on only
these two legs. The direction for marker $i$ is $H_i=(\mathcal D(L_i),0)$ in the
variables $(A,\bb)$.

\paragraph{Mixed variations.}
For $S\subseteq\Jj$ write $[S]z$ for the mixed partial of a rational function
$z\in\FV$ contracted with these directions. For $S=\{i_1,\ldots,i_l\}$ in
increasing order of position, the definition is
\[
 [S]z=\sum_{t_1,\ldots,t_l} H_{i_1,t_1}\cdots H_{i_l,t_l}
         \,\partial_{t_l}\cdots\partial_{t_1}z,\qquad
 [\varnothing]z=z,
\]
where the $t_j$ run over input variables. The partials are taken before
contraction. In particular they never differentiate the chosen directions. There
is no division by factorials. The ordinary Leibniz rule gives
\begin{equation}\label{eq:leibniz}
         [S](zv)=\sum_{T\subseteq S}[T]z\,[S\setminus T]v .
\end{equation}
One can induct on $|S|$, removing the first marker and assigning it to one
factor. The result also applies entrywise to scalar-vector and matrix products.
Every nonempty variation of a free coefficient vanishes. A variation of order at
least two of an input vanishes. Our choice of directions gives the additional
identity
\begin{equation}\label{eq:silent}
           [\{i\}]a=0\quad\text{if the weight $a$ occurs in interval $\sigma(i)$.}
\end{equation}

\begin{lemma}[Reading the word]\label{lem:read}
Put $Q_S=g^{-1}([S]J) A g$. For a leg assignment $\ell$, let $p_0$ and $q_d$ be
the coordinates selected by the exterior legs in $I_0$ and $I_d$. Then
\[
                    (Q_{\Jj})_{p_0q_d}=(-1)^d W(\ell).
\]
\end{lemma}
\begin{proof}
Since $AJ=I$, \eqref{eq:leibniz} gives
\[
       Q_\varnothing=I,\qquad
       Q_S=-\sum_{i\in S} L_i Q_{S\setminus\{i\}}\quad(S\ne\varnothing).
\]
Consider column $q_d$. All entries of this column in rows $C$ vanish by
induction. Indeed such a row is outside $B$, and the matrix unit in
\eqref{eq:lift} has its row outside $C$. Terms from columns in $C$ vanish by the
induction hypothesis. Thus at any row outside $B$ we can use the prescribed
matrix units in the recurrence.

Starting at $p_0$, only the unit of position zero can contribute and its row
must agree with the initial leg. The recurrence then continues at the column
selected by this slot, in $I_1$. Inductively the next slot is forced, and the
two ends of the next wire must agree. The last check is made by
$Q_\varnothing=I$ against $q_d$. This yields the indicated sign and every
equality in $W$ exactly once.
\end{proof}

\section{Stopping the product rule}\label{sec:stop}

We now show that the expansion of $Q_{\Jj}$ can be grouped as in
\eqref{eq:expand}. The argument works backwards through vector operations. Think
of $P$ as the set of markers already assigned to weights, leaving $P^c$ to be
applied to the current vector. A true prefix $P_t$ is the set of the first $t$
slots in \eqref{eq:word}, including $P_0=\varnothing$.

\subsection{The order test}

Call a set $P$ \emph{live} if it is one of the following.
\begin{itemize}
\item The empty set or a singleton $\{\fB_j\}$.
\item The prefix through $\fA_r$, with zero, one or two additional distinct
$\fB_j$ for $j\ge r$.
\end{itemize}
For any live set, $t(\mu(\Front(P)))$ is $-3,-1$, or $1$. In fact the empty set
starts at $-\delta_0$, the prefix through $\fA_r$ gives $\delta_r$, and an extra
$\fB_j$ subtracts $\delta_j+\delta_{j+1}$.

\begin{lemma}\label{lem:test}
Given live $P$ and $i\notin P$, one may stop at $\single(P,i)$ or
$\splitc(P\cup\{i\})$ belonging to $\Cc$, or continue with $P\cup\{i\}$ live. In
the continuation case, for $0\le t<d$ we have
\begin{equation}\label{eq:prefix}
       P\cup\{i\}=P_{t+1}
        \ \Longrightarrow\ P=P_t\ \text{ and }\ \sigma(i)=t .
\end{equation}
\end{lemma}
\begin{proof}
For $i=\fA_l$ stop at a single unless $\mu(\Front(P))+\delta_l=0$. The total in
the nonzero case meets Definition~\ref{def:legal}. In the zero case the total
before addition must have been $-1$. If $P$ was empty this forces $l=0$.
Otherwise $P$ was the prefix through $\fA_r$ with one extra $\fB_j$. Then
$j\ge r$, $l>r$ and
\[
                  \delta_r+\delta_l=\delta_j+\delta_{j+1}.
\]
The coordinate $r$ forces $j=r$, whence $l=r+1$. Both continuations append the
correct next slot.

For $i=\fB_l$, stop at a split if the old total is $-3$, which makes the new
total $-5$. Otherwise the set stays live. A prefix containing $\fB_l$ must
contain $\fA_l$. Thus a first slot $\fB_l$ cannot give a prefix. After a prefix
through $\fA_r$, an extra $\fB_l$ in a true prefix must have $l=r$, and two
distinct extra $\fB$ slots cannot give a prefix. This proves \eqref{eq:prefix}.
Each stopping cut belongs to the collection constructed in
Section~\ref{sec:word}.
\end{proof}

For example, let $k=2$. After $\fA_0,\fB_1$ the test for $\fA_1$ gives
$\delta_0-\delta_2$, so this contribution stops at a single. After $\fA_0,\fB_0$
the same test gives zero. In that case we have a true prefix and must keep track
of the interval number.

\subsection{Fixed factors and repeated use}

For a vector $v$ define
\[
       T_S(v)=\sum_a ([S]v_a)(A g)_{a q_d}.
\]
This depends only on $\Back(S)$. Similarly $[S]z$ depends only on $L(S)$.
Dependence here concerns the leg assignment. Field elements themselves cost no
legs.

From the scalar program of Lemma~\ref{lem:network} form a set $G$ of pairs,
recording $(z,v)$ for a product $zv$ and $(z/v,v)$ for a quotient $z/v$. Take as
labels the disjoint union of $G$ with the set of distinct pairs occurring in $w$.
This gives
\begin{equation}\label{eq:labels}
                       |\Ic|\le p+q\le 12s+4n.
\end{equation}
\par\noindent\begin{minipage}{\linewidth}
Fix $X,Y$ in \eqref{eq:expand} by the following table, taking zero in the other cases.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Cut & Label & $X$ & $Y$\\
\midrule
$\pair(i,j)$ & $(z,v)\in G$ & $[\{i\}]z$ & $[\{j\}]v$\\
$\single(P,i)$ & $(a,v)$ in $w$ & $[\{i\}]a$ & $T_{(P\cup\{i\})^c}(v)$\\
$\splitc(P)$ & $(a,v)$ in $w$ & $1$ & $T_{P^c}(v)$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}\par
Each factor is independent of legs outside its indicated set. Let $\Vv$ be the
space of all right sides of \eqref{eq:expand} as the functions $Z$ vary. It is a
vector space over $\overF$. In particular a sum of arbitrarily many terms using
a given cut and label can be collected by adding their $Z$ factors. The number
of labels therefore counts distinct recorded pairs, even if they occur in many
paths or intervals.

\begin{lemma}\label{lem:scalar}
For any value $z$ of the scalar program, $|S|\ge2$, and $f$ depending only on
legs outside $L(S)$, we have $f[S]z\in\Vv$.
\end{lemma}
\begin{proof}
Induct through that program. The claim holds for the starting values by
vanishing and passes through free operations. In \eqref{eq:leibniz} for a
product, if one factor receives at least two markers, use induction on this
factor. The other factor can be included in $f$ since its markers are disjoint.
The only remaining possibility is one marker on each factor. This is the first
row of the table with the corresponding ordered pair.

For $z=u/v$ write $u=zv$ and solve for the full variation,
\[
          v[S]z=[S]u-\sum_{T\subsetneq S}[T]z\,[S\setminus T]v .
\]
Use induction on $|S|$ for the smaller variations of $z$ and program induction
for $u,v$. The one-plus-one case uses the recorded pair $(z,v)$. Since $v\ne0$
and it uses no legs, division by it preserves membership in $\Vv$.
\end{proof}

\subsection{Why a contribution must stop}

At interval number $a$ impose the condition
\begin{equation}\label{eq:safe}
             P=P_t,\quad 0\le t\le d
               \quad\Longrightarrow\quad t\le a\ \text{ and }\ t<d.
\end{equation}
It holds at the start with $P=\varnothing$ and persists as $a$ increases. It rules out $P=\Jj$.

\begin{lemma}\label{lem:route}
Take any initial part of the vector program. Its reverse list is a suffix of $w$,
say with the first $\nu$ occurrences removed. Let $v$ be any vector available at
the end of this part. For every live $P$ satisfying \eqref{eq:safe} at
$a=\lfloor\nu/u\rfloor$ and every $f$ on $\Front(P)$,
\[
                             f T_{P^c}(v)\in\Vv .
\]
\end{lemma}
\begin{proof}
Induct on this initial part, keeping the removed list as a parameter. At an
initial vector, $P^c$ is nonempty by \eqref{eq:safe}, so the variation vanishes.
Free linear operations preserve the claim. Consider a last weighted operation
$zv$. For the preceding program the removed list has one more entry. Its
interval number is at least $a$, so \eqref{eq:safe} still holds for $P$. The
induction hypothesis applies to all previous vectors. For the new vector expand
\[
           f T_{P^c}(zv)
               =\sum_{U\subseteq P^c} f[U]z\,T_{P^c\setminus U}(v).
\]
If $|U|\ge2$, Lemma~\ref{lem:scalar} applies to $[U]z$ since both other factors
avoid $L(U)$. If $U$ is empty, put $z$ into $f$ and apply induction.

Suppose $U=\{i\}$. The term is zero if $\sigma(i)=a$ by \eqref{eq:silent}.
Otherwise use Lemma~\ref{lem:test}. A single uses the second row of the table
with $Z=f$. A split uses the last row with $Z=f[\{i\}]z$ on the enlarged front.
In the continuation case use the same enlarged front and multiplier for
induction. To check \eqref{eq:safe}, suppose $P\cup\{i\}=P_{t+1}$. By
\eqref{eq:prefix} and \eqref{eq:safe} we have $t=\sigma(i)\le a$. Equality was
excluded, so $t+1\le a$. Moreover $a<d$ since the current occurrence exists and
$q\le du$. This proves the induction step even when the same weight occurs in
different intervals.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:word}]
Use Lemma~\ref{lem:route} at $\nu=0$, $P=\varnothing$ on each row $v_j$ of $J$,
with $f=(g^{-1})_{p_0j}$. The sum of these expressions is $(Q_{\Jj})_{p_0q_d}$.
Lemma~\ref{lem:read} and closure under multiplication by $((-1)^d)^{-1}$ put $W$
in $\Vv$. Equations \eqref{eq:menu} and \eqref{eq:labels} give the counts.
\end{proof}

\section{Pricing the word}\label{sec:price}

We now prove Proposition~\ref{prop:cost}. We recall the rules used from OpenAI's
spectral geometry \cite{E,L}. We work over the field of the decomposition, which
can be the large field $\overF$. A spectral space assigns a nonnegative price
$\cost$ to a tensor with its legs placed at a finite list of sites. Legs at the
same site are grouped. We use zero as an upper-bound convention for the zero
tensor. Write $\D(S)$ for the price of a single common binary label on a
nonempty finite set of sites $S$.

\begin{itemize}
\item An equality wire of dimension $m$ between two sites costs their distance
times $\log m$. Prices add for independent products of nonzero tensors. Local
linear maps cannot increase price. In particular we may move a leg by
contracting an equality wire.
\item A shared label of size $l\ge1$ on $S$ costs $\D(S)\log l$. The price of a
sum of $b$ tensors of the same format on $S$ is at most the largest of their
prices plus $\D(S)\log b$.
\item $\D$ is monotone and submodular on intersecting sets. Also $\D(\{x,y\})=d(x,y)$ and
\begin{equation}\label{eq:tri}
       2\D(\{x,y,z\})\le d(x,y)+d(y,z)+d(z,x).
\end{equation}
\end{itemize}
See \cite[Sections 2--4]{E},
\oai{IntersectingSubmodularity}{intersecting submodularity} and
\oai{TriangleSemiperimeter}{the semiperimeter bound} in \cite{L}. We use the
flats of \cite[Theorem 1.2]{E}. Theorem~\ref{thm:sheet} and
Corollary~\ref{cor:unit} in Appendix~\ref{app:sheet} give the two additional
geometric facts we need.

To see how the rules interact, a cut can be realized by placing one copy of its
label at each of three centers and sending each output index to its assigned
site. Moving the centers closer to their legs saves wire length but can increase
the cost of sharing the label. We will need a strict saving when the label
carries $2\log m$ bits.

Let $x_l$ be the site of leg $l$ and $O$ a common origin. We will have
$d(x_l,O)=1$ and opposite ends of each wire at distance two. Thus
\begin{equation}\label{eq:target}
                            \cost(W)=2D\log m .
\end{equation}
Suppose a cut has leg sets $U_1,U_2,U_3$ and choose three centers $y_1,y_2,y_3$,
possibly coincident. Put
\[
   \save(U,y)=\sum_{l\in U}\big(1-d(y,x_l)\big),\quad
   B_y=\D(\{y_1,y_2,y_3\}),\quad
   \gamma=\frac1{10^{10}D}.
\]
At the centers, the inner sum over $\Ic$ in \eqref{eq:expand} is obtained by
local maps on a shared label of size $|\Ic|$. Indeed each center emits its own
factor conditional on the label, and the shared label sums their products. An
empty leg set allows a scalar factor. There is at least one label because the
word is nonzero. Move the legs to their sites. The total price of this term of
the outer sum is at most
\begin{equation}\label{eq:move}
                 B_y R+\Big(2D-\sum_{a=1}^3\save(U_a,y_a)\Big)\log m .
\end{equation}
We seek centers satisfying
\begin{equation}\label{eq:margin}
             B_y\le3,\qquad
             \sum_{a=1}^3\save(U_a,y_a)\ge2B_y+\gamma.
\end{equation}
Then \eqref{eq:move} is at most $(2D-\gamma)\log m+3(R-2\log m)$, by $R\ge2\log m$.

\subsection{Placing the legs}

Work first in a spectral Euclidean flat, inside a CAT$(0)$ spectral space.
Reserve a $2h$-dimensional subspace $S$ for use in the shared label estimate. In
the orthogonal complement take mutually orthogonal unit vectors
\[
                    e,\quad g_0,\ldots,g_k,\quad f_0,\ldots,f_{k+1}.
\]
The $g_i$ here denote coordinate vectors. Let
\[
 \alpha=\frac{51}{100},\quad \rho=\frac15,\quad
 \beta=1-\rho-2\alpha^2=\frac{1399}{5000},\qquad
 v_i=\sqrt{\rho}\,e+\sqrt{\beta}\,g_i+\alpha(f_{i+1}-f_i).
\]
These are unit vectors. Distinct $v_i,v_j$ have inner product at most $\rho$,
equal to $\rho-\alpha^2$ for neighbors. Put the two exterior legs at $-v_0,-v_k$
and both legs of $\fA_i$ at $v_i$.

We would obtain the right wire lengths by putting both remaining ends at their
old antipodes. The neighboring-pair calculation in Section~\ref{sec:neighbor}
needs more. It uses two heights of opposite signs in the old flat and the same
sign in a new half-ball.

For each $\fB_j$ use the hyperplane $H_j=f_{j+1}^{\perp}$. Attach an isometric
copy of the positive unit half-ball along its intersection with $H_j$, using
Theorem~\ref{thm:sheet} successively. Write $b_j$ for the new isometry. It fixes
the equatorial unit ball and preserves the old space at every step. For $v=v_j$
or $v_{j+1}$ let
\[
      R_j(v)=\operatorname{proj}_{H_j}v-\alpha f_{j+1}.
\]
The two $v$'s have heights $\alpha,-\alpha$ above $H_j$. Put the two legs of
$\fB_j$, in order, at
\[
                       b_j(-R_j(v_j)),\qquad b_j(-R_j(v_{j+1})).
\]
Both lie at unit distance from $O$. The distance from $v$ to $b_j(-R_j(v))$ is
two. Indeed the projection has norm strictly less than one, and the squared
distance given by the sheet theorem is
$4\nm{\operatorname{proj}_{H_j}v}^2+4\alpha^2=4$. This proves \eqref{eq:target}
including the two exterior wires.

For the sum over cuts we use the reserved $2h$ dimensions. Each leg site, or
tip, is the top of a Euclidean unit half-ball based on the unit ball of $S$. For
an old tip $a$ use $(w,t)\mapsto w+ta$. For a new tip use
$(w,t)\mapsto b_j(w-tR_j(v))$. These maps are isometries on $\nm w^2+t^2\le 1$,
$w\in S$, $t\ge0$, by orthogonality to $S$. By Corollary~\ref{cor:unit},
\begin{equation}\label{eq:tips}
              \D(\{x_l:l\text{ a leg}\})\le 3\sqrt{2h}+2D\,2^{-h}
                                    \le3\sqrt{2h}+1.
\end{equation}
Only one sheet at a time was used for a wire. No distances between two new sheets are needed.

\subsection{Moving legs within common hyperplanes}

For an integer vector $c$ set $\V(c)=\sum_i c_i v_i$. Call a unit vector $p$
admissible for a set $U$ of legs if $p\in H_j$ whenever $U$ contains a leg of
$\fB_j$. Let $\Pi_U$ zero out the coordinates $f_{j+1}$ for these $j$.

\begin{lemma}\label{lem:move}
For $0\le z\le1$ and $p$ admissible for $U$,
\begin{equation}\label{eq:movelem}
             \save(U,zp)\ \ge\ z\ip{p}{\V(\mu(U))}-Dz^2 .
\end{equation}
If $\Pi_U\V(c)\ne0$ we can choose such a $p$ with $\ip{p}{\V(c)}=\nm{\Pi_U\V(c)}$.
\end{lemma}
\begin{proof}
A leg in the old flat is at the vector $a=\pm v_i$ specified by its integer
vector. For a leg on a sheet, the point $zp$ belongs to the attaching
hyperplane, so we can measure distance in that sheet. Its leg vector there has
the same inner product with $p$ as the corresponding $a=-v_i$. For a unit vector
the length in question is at most
\[
            \sqrt{1-2z\ip pa+z^2}\ \le\ 1-z\ip pa+z^2/2 .
\]
Sum over at most $2D$ legs. The last assertion follows by normalizing the projection.
\end{proof}

Write
\[
    Q_U(c)=\nm{\Pi_U\V(c)}^2,\qquad
    b(c)=\rho\, t(c)^2+\beta\sum_i c_i^2 .
\]
The coordinates $e,g_i$ survive every projection, giving $Q_U(c)\ge b(c)$.
Moreover if $U,T$ have no $\fB$ slot in common, each $f$ coordinate survives in
at least one projection. Thus
\begin{equation}\label{eq:sumscore}
                  Q_U(c)+Q_T(-c)\ge \nm{\V(c)}^2+b(c).
\end{equation}
These elementary inequalities will handle all cuts except a neighboring pair.

\section{Finding centers for each cut}\label{sec:centers}

Set $\tau=1/(100D)$. We will use
\begin{equation}\label{eq:step}
                   (D+1/2)\tau^2+\gamma\le\tau/40 ,
\end{equation}
which follows by substitution for $D\ge1$. The conditions \eqref{eq:margin} are
symmetric under relabeling the three groups.

\paragraph{Two groups at one center.}
Suppose $U$ is the union of two groups and $\nm{\Pi_U\V(\mu(U))}\ge2+1/25$. Put
their centers at $\tau p$ as in Lemma~\ref{lem:move}, and the third at $O$. Then
$B_y=\tau$ and the total saving is at least $(2+1/25)\tau-D\tau^2$, sufficient
by \eqref{eq:step}.

Use this for a split, taking the empty group and the front, or for a pair of two
$\fA$'s or two $\fB$'s, taking those two slots. In each case $|t(c)|\ge4$ for
$c=\mu(U)$. Integrality gives $\sum_i c_i^2\ge |t(c)|$, so
$b(c)\ge16\rho+4\beta>(2+1/25)^2$.

For a pair $\fA_i,\fB_j$ with $i\notin\{j,j+1\}$, take those two slots. Then
\[
      \V(\mu(U))=2v_i-v_j-v_{j+1}\in H_j .
\]
Its squared norm is at least $6-6\rho-2\alpha^2>(2+1/25)^2$ by the inner product
bounds. This proves \eqref{eq:margin} in these cases.

\paragraph{A single.}
Let the isolated slot be $\fA_i$, let $U$ be the front, $T$ the back, and put
$c=\mu(U)+\delta_i$. Then $\mu(T)+\delta_i=-c$ since the total vector of all
legs is zero. We claim
\begin{equation}\label{eq:singledir}
          \max\{Q_U(c),Q_T(-c)\}\ge (1+1/40)^2.
\end{equation}
By legality, $c\ne0$ and $t(c)$ is $0$ or $\pm2$. For total $\pm2$,
$b(c)\ge4\rho+2\beta$ suffices. If $\sum c_i^2\ge4$, $4\beta$ suffices. In the
remaining case a nonzero integral vector of sum zero and squared norm less than
four must equal $\delta_l-\delta_j$ for $l\ne j$. Indeed, it has a positive and
a negative entry and subtracting one such difference leaves a vector of sum zero
and squared norm at most one. Thus $\nm{\V(c)}^2\ge2-2\rho$. Equation
\eqref{eq:sumscore} gives a maximum at least $1-\rho+\beta$, proving
\eqref{eq:singledir}.

If needed, interchange $U,T$ and replace $c$ by $-c$ so that $Q_U(c)$ attains
the maximum. Put the isolated center at $v_i$, the center for $U$ at $\tau p$
for the normalized projection of $\V(c)$, and the remaining center at $O$. The
isolated legs save two. By \eqref{eq:tri},
\[
              2B_y\le2+\tau-\tau\ip p{v_i}+\tau^2/2 .
\]
This implies $B_y\le3$. Subtracting this bound from the saving given by
Lemma~\ref{lem:move} and the two isolated legs gives at least
$\tau(\ip p{\V(c)}-1)-(D+1/2)\tau^2\ge\gamma$.

\subsection{A neighboring pair}\label{sec:neighbor}

Suppose $\fA_i$ is adjacent to $\fB_j$ in the word. Let $l$ be the other element
of $\{j,j+1\}$. Abbreviate
\[
    v=v_i,\quad w=v_l,\quad
    R'=R_j(v),\quad S'=R_j(w),\qquad
    \eta=\ip{R'}{S'}=\rho+\alpha^2.
\]
Indeed the old inner product was $\rho-\alpha^2$, and changing the two opposite
normal coordinates to the same $-\alpha$ adds $2\alpha^2$. In particular
$1\le\nm{R'-S'}\le2$.

Choose the signed unit normal $p=\pm f_{j+1}$ with $\ip p{w-v}=2\alpha$. Put
\[
  z=\frac1{10^5D},\qquad u=\frac z{100},\qquad
  x=v,\qquad y=b_j(-zS'),\qquad t=up .
\]
Use $x$ for $\fA_i$, $y$ for $\fB_j$, and $t$ for all other legs. The three savings are at least
\begin{equation}\label{eq:adjgain}
                    2,\qquad z(1+\eta)-z^2,\qquad 2\alpha u-Du^2 .
\end{equation}
For the second, the distances in the new sheet are $1-z$ and at most
$1-z\eta+z^2/2$. For the third, the remaining integer vector is
$\delta_l-\delta_i$ and $p$ is admissible since no leg of $\fB_j$ remains.

The key is a bound on the label price at the three centers. Join them through
the two common points
\[
                       O=0,\qquad Z=\frac{z}{1+z}(R'-S').
\]
Here $Z\in H_j$ and $z/2\le\nm Z\le1$, so it is a point of the shared equator.
Apply submodularity twice to the three sets $\{a,Z,O\}$ for $a=x,y,t$, keeping
the common pair in both intersections. By monotonicity and \eqref{eq:tri},
\begin{align}
        2\D(\{x,y,t\})
        &\le 2\sum_{a=x,y,t}\D(\{a,Z,O\})-4\nm Z \notag\\
        &\le 1+z+u+d(x,Z)+d(y,Z)+d(t,Z)-\nm Z .\label{eq:glue}
\end{align}
Using $Z$ as an extra common point lets us estimate the two terms from different
sheets as a single straight segment. In fact $d(x,Z)=\nm{R'-Z}$ because $v$ and
$R'$ have the same projection and absolute height. Also $d(y,Z)=\nm{Z+zS'}$ in
the new sheet. In Euclidean coordinates $Z$ divides the segment from $R'$ to
$-zS'$, so
\[
 d(x,Z)+d(y,Z)=\nm{R'+zS'}\le 1+z\eta+z^2/2 .
\]
\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[xshift=-3cm]
\draw[line,thick] (-2.2,0)--(2.2,0) node[right] {$H_j$};
\draw[ink,very thick] (-1.7,-.95) -- (0,0) ;
\node[ink] at (-1.42,-.34) {$d(x,Z)$};
\draw[rust,very thick] (0,0) -- (1.02,.57) ;
\node[rust] at (.05,.58) {$d(y,Z)$};
\fill[ink] (-1.7,-.95) circle(1.6pt) node[left] {$R'$};
\fill[rust] (1.02,.57) circle(1.6pt) node[above right] {$-zS'$};
\fill[sea] (0,0) circle(1.7pt) node[below right] {$Z$};
\end{scope}
\begin{scope}[xshift=3cm]
\draw[line,thick] (-1.8,-.55)--(1.9,-.55) node[right] {$H_j$};
\draw[sea,very thick] (-1.24,-.55) -- (1.2,-.55) node[midway,below] {$\nm Z$};
\draw[ink,thick] (1.2,-.55) -- (1.2,.64) node[midway,right] {$u$} -- (-1.24,-.55)
 node[midway,above left=-1pt] {$d(t,Z)$};
\draw[sea] (.98,-.55)--(.98,-.33)--(1.2,-.33);
\fill[sea] (-1.24,-.55) circle(1.7pt) node[below] {$Z$};
\fill[ink] (1.2,-.55) circle(1.6pt) node[below] {$O$};
\fill[ink] (1.2,.64) circle(1.6pt) node[above] {$t$};
\end{scope}
\end{tikzpicture}

{\small The two distances through $Z$ form a straight segment in Euclidean coordinates.\\
The third distance comes from a right triangle. The drawings use different scales.}
\end{minipage}
\end{center}
Finally $p$ is orthogonal to $Z$, giving
$d(t,Z)=\sqrt{\nm Z^2+u^2}\le\nm Z+u^2/z$. Hence
\begin{equation}\label{eq:adjcost}
       2\D(\{x,y,t\})\le 2+z(1+\eta)+z^2/2+u+u^2/z\le6 .
\end{equation}
Subtract \eqref{eq:adjcost} from the total in \eqref{eq:adjgain}. The difference is at least
\[
          (2\alpha-1)u-\tfrac32 z^2-Du^2-u^2/z
               \ \ge\ \gamma.
\]
For example, after division by $z$ the positive term is $2/10^4$, while the
three losses are at most $3/(2\cdot10^5),10^{-9},10^{-4}$ and $\gamma/z=10^{-5}$.
This proves \eqref{eq:margin}. The small positive coefficient $2\alpha-1$
explains the choice $\alpha>1/2$.

\begin{proof}[Proof of Proposition~\ref{prop:cost}]
All legal cuts satisfy \eqref{eq:margin}. Use \eqref{eq:move} for each, and the
sum bound with \eqref{eq:tips} for the whole decomposition. Since
$\log|\Cc|\le4\log D\le4h$, we obtain
\[
   2D\log m\le(2D-\gamma)\log m+3(R-2\log m)+4h(3\sqrt{2h}+1).
\]
This is \eqref{eq:cost}.
\end{proof}

\clearpage
\section{Balancing the block size and the number of cuts}\label{sec:parameters}

The interval length can be a constant fraction of $n^2$ because
Lemma~\ref{lem:lift} leaves almost $r^2$ constraints available.
Consequently $D$ can be of order $1+s/n^2$. The tensor estimate
forces $\log m/D$ to be at most a constant times
$(\log\log n)^{3/2}$ in the range of interest. We make this calculation explicit.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Write $x=\log n$, $y=\log x$, and $P=y\sqrt y$. We use the following conditions on $n$,
\begin{equation}\label{eq:large}
        n\ge100,\quad x,y\ge1,\quad 8192x\le n,\quad
                         2\cdot10^{15} P\le x .
\end{equation}
They hold eventually. Indeed $(\log a)^3\le216a$ for $a\ge1$ by $\ln2\ge1/2$ and
$\exp(t)\ge1+t$ with $t=(\ln a)/3$. Hence $x^3\le216n$ and $y^3\le216x$ for
large $n$. These give \eqref{eq:large} once $x\ge2000$ and $y\ge10^{18}$, using
$P\le y^2$. The case $s>n^2x$ is immediate, so take $s\le n^2 x$.

Choose
\[
  r=\lfloor n/4\rfloor,\quad u=r^2-1,\quad
  k=\left\lfloor\frac{6s+2n}{u}\right\rfloor+1,\quad
  D=2k+2,\quad m=\left\lfloor\frac n{2D}\right\rfloor .
\]
Since $r\ge n/8$ and $r\ge2$, $u\ge n^2/128$. Therefore
\begin{equation}\label{eq:width}
                 D n^2\le 256(6s+2n)+4n^2
                         \le 1600s+10n^2 .
\end{equation}
It follows that $D\le2048x$ and $4D\le n$. In particular $m\ge1$ and $n\le4Dm$.
The blocks fit since $2r+Dm\le n$, and $6s+2n\le(2k+1)u$, so
Proposition~\ref{prop:word} applies.

Set $h=\lceil y\rceil+12$ and $R=2x+h$. We have $h\le14y$, $4h\le x$ and
$2^h\ge4096x\ge2D$. The label count in \eqref{eq:labels} satisfies
\[
                 |\Ic|\le12s+4n\le n^2 2^h=2^R .
\]
Since $m\le n\le4Dm\le2^{h+1}m$ we have $x/2\le\log m\le x$ and
$0\le R-2\log m\le5h$. Now Proposition~\ref{prop:cost} gives
\[
   \frac{x}{2\cdot10^{10} D}
      \le 15h+4h(3\sqrt{2h}+1)\le5000P ,
\]
where we used $\sqrt{2h}\le6\sqrt y$. Consequently $x\le10^{14} D P$. Multiply
by $n^2$ and apply \eqref{eq:width},
\[
              n^2x\le 10^{14}(1600s+10n^2)P .
\]
By \eqref{eq:large} the term $10^{15}n^2 P$ is at most $n^2x/2$. Absorbing it
gives $n^2x\le10^{18}sP$, as required. Any ordinary circuit is also allowed over
$C_0$ since $K\subseteq C_0$. A full solver returns the unique solution, so we
can take its first coordinate. Finally, $x/P\ge y/216$ by $y^3\le216x$ and
$P\le y^2$. Since $y\to\infty$, the bound exceeds $cn^2$ eventually for every
fixed $c>0$.
\end{proof}

\paragraph{The remaining gap.}
For a fixed field of positive characteristic we now have a superquadratic
lower bound and an upper exponent of $9/4$. The dependence on the length
of the word is significant. The gain in \eqref{eq:cost} is proportional
to $(\log m)/D$, while \eqref{eq:width} allows $D$ to grow with $s/n^2$.
For the choice of $k$ above, if $s$ grows like $n^{2+\delta}$ with
$0<\delta<1$, then $D$ grows like $n^\delta$ and the gain tends to zero.
The estimate thus leaves open whether the exponent can be smaller
than $9/4$ in any such field.

\clearpage
\appendix
\section{The geometric ingredients}\label{app:sheet}

The proof in Section~\ref{sec:price} uses two facts about enlarging
a Euclidean flat. First, the new metric must make certain pairs of
unit vectors exactly two units apart. Second, the price of the label
shared by all leg sites must remain small. We give both arguments here,
using the spectral-space results specified below. The indeterminates
of the solve play no role in this appendix.

OpenAI's \oai{SpectralBookTheorem}{construction of a spectral three-page book}
\cite{L} gives three pairwise opposite directions at a point. We add a sheet to
a \emph{specified} space. We need to keep the entire old space, including tensor
prices away from the flat, and to compute distances to points outside the flat
used in the construction. These distance formulas permit repeated attachments
along different hyperplanes of the original flat. We only construct the bounded
part of the new sheet that is needed for these operations.

We use spectral spaces over a fixed, arbitrary field $k$ in the sense of
\cite[Sections 2--4]{E}. The precise price rules used below are recalled in
Subsection~\ref{sec:prices}. A price-preserving map preserves $\prc{T}{x}$ for
every finite tensor $T$ and every placement $x$, and is therefore an isometry.

\begin{theorem}[Relative sheet]\label{thm:sheet}
Let $X$ be a CAT$(0)$ spectral space and let $f:E\to X$ be an isometry from a
nonzero finite-dimensional real Euclidean space. Write $E=H\oplus\R e$
orthogonally with $\nm e=1$. There is a CAT$(0)$ spectral space $Y$ containing a
price-preserving copy of $X$, and an isometry
\[
 b:\{u+se:u\in H,\ s\ge0,\ \nm u^2+s^2\le1\}\longrightarrow Y
\]
agreeing with $f$ when $s=0$. Suppose $z\in X$, $p\in H$, $\nm p<1$ and $r\ge0$ satisfy
\begin{equation}\label{eq:model}
 d(z,f(w))^2=\nm{w-p}^2+r^2\qquad(w\in H).
\end{equation}
Then
\begin{equation}\label{eq:distance}
 d(z,b(q+se))^2=\nm{p-q}^2+(r+s)^2
\end{equation}
throughout the displayed half-ball.
\end{theorem}

For $z=f(p+te)$ we take $r=|t|$. For $z$ in a larger old Euclidean space
containing $f(E)$, $r$ is the length of the whole component normal to $f(H)$.
The latter observation is useful even if the dimension of $E$ is just one. At a
point $p$ of norm one with $r=0$, the distance follows directly from agreement
and isometry.

\begin{center}
\begin{tikzpicture}[scale=1,>=Latex,font=\small]
\coordinate (o) at (0,0);
\fill[sea!9] (-2.85,-.28)--(1.85,-.28)--(2.85,.6)--(-1.85,.6)--cycle;
\draw[line] (-2.85,-.28)--(1.85,-.28)--(2.85,.6)--(-1.85,.6)--cycle;
\fill[ink!8] (-2.35,.16) --(2.35,.16)-- (1.3,-1.03)--(-3.4,-1.03)--cycle;
\draw[ink!70] (-2.35,.16)--(-3.4,-1.03)--(1.3,-1.03)--(2.35,.16);
\fill[rust!9] (-2.35,.16)--(2.35,.16)--(2.75,1.35)--(-1.95,1.35)--cycle;
\draw[rust] (-2.35,.16)--(-1.95,1.35)--(2.75,1.35)--(2.35,.16);
\draw[ink,thick] (-2.35,.16)--(2.35,.16) node[right=2pt] {$H$};
\draw[ink,very thick] (-1.84,-.75) node[left=2pt] {$z$} --(.1,.16);
\draw[rust,very thick] (.1,.16)--(1.5,1.05) node[above=9pt,inner sep=1.2pt] {$b(q+se)$};
\draw[ink,dashed] (-1.84,-.75)--(-1.04,.16) node[above=2pt] {$p$};
\draw[rust,dashed] (1.5,1.05)--(1.2,.16) node[below=2pt] {$q$};
\foreach \x/\y in {-1.84/-.75,.1/.16,1.5/1.05} \fill[ink] (\x,\y) circle(1.55pt);
\node[ink,anchor=east] at (-3.08,-.45) {old sheet};
\node[rust,anchor=west] at (2.85,.97) {new sheet};
\end{tikzpicture}

{\small The shortest path crosses $H$ at $(sp+rq)/(r+s)$ when $r+s>0$.}
\end{center}

\subsection{Price rules and the input from spectral geometry}\label{sec:prices}

We state the results we use, including the parts available directly in the
public Lean library \cite{L}. Write $\D(S)$ for the price of a common binary
label on a nonempty finite set $S$ of sites. Its tensor is
$\sum_{i=0}^1\bigotimes_{s\in S} e_i$. When $S$ has positive diameter the price
of a nonzero tensor is $\D(S)\log_2 F_S(T)$ for a normalized spectral point
$F_S$. Such a point assigns a nonnegative real number to a tensor, is additive
on direct sums and multiplicative on tensor products, is monotone under local
linear maps, and takes the value $q$ on a shared label of size $q$. The notation
$H$ here denotes the price $\cost$ of Section~\ref{sec:price}. Tensors with
several indices at one site are grouped there. Missing sites get one-dimensional
factors. Compatibility means that these conventions preserve the price even when
the ambient finite set changes. A single site has price zero. For upper
estimates one may set the price of the zero tensor to zero, as in the Lean
development. Equalities for products are used only for nonzero factors.

Local linear maps cannot increase price. Independent tensor products add prices,
and a $q$-valued label shared among the sites in $S$ costs $\D(S)\log_2 q$. In
particular $\D(\{x,y\})=d(x,y)$. For an ordinary sum of $m$ tensors in a common
format, all placed on $S$, one has
\[
 H\Big(\sum_j T_j\Big)\le \max_j H(T_j)+\D(S)\log_2 m.
\]
Indeed local addition maps the direct sum to the ordinary sum. These statements
follow from the normalization, monotonicity and semiring laws of the spectral
point. A wire between sites may be contracted to move an index, at a cost of its
length times the logarithm of the index dimension.

We use joint convexity of price along simultaneous geodesics \cite[Proposition
3.3]{E}. For any three sites, as in \eqref{eq:tri},
\begin{equation*}
 \D(\{a,b,c\})\le \half\big(d(a,b)+d(b,c)+d(c,a)\big).
\end{equation*}
The price $\D$ is monotone and submodular for intersecting sets. Thus, for
nonempty $A\subseteq B$,
\[
 \inc{U}{A}:=\D(A\cup U)-\D(A)\ \ge\ \inc{U}{B}.
\]
See the proofs in
\oai{TriangleSemiperimeter}{the triangle module} and
\oai{IntersectingSubmodularity}{the submodularity module} of \cite{L}. It
follows that adding points of a segment whose ends are already present costs
zero. On any convex isometric Euclidean chart in a CAT$(0)$ spectral space the
flat law is
\begin{equation}\label{eq:widthG}
 \D(S)=W(S):=\sqrt{2\pi}\,\E\max_{u\in S}\ip{G}{u},
\end{equation}
where $G$ is a standard Gaussian in the chart's coordinate space. See
\cite[Theorems 1.1 and 5.3]{E} and the local version
\oai{SpectralFlatLaw}{\texttt{flatDiagonalLaw\_chart}}. Complete CAT$(0)$
extensions preserving prices exist by
\oai{Theorem}{\texttt{exists\_complete\_catZero\_extension}}. The existence of
Euclidean spectral flats in every finite dimension over $k$ is \cite[Theorem
1.2]{E}.

\subsection{Keeping an ambient space in the doubling argument}

Choose coordinates on $E$ with last vector $e$. For the moment use an isometric
chart $a:Q\to X$ on $Q=[-2,2]^{\dim E}$, write $P=\half Q$, and write $o=a(0)$.
The sets $C=\corn P$ and $D=\corn Q$ denote vertices in the coordinate space.

\begin{lemma}[Relative doubling]\label{lem:margin}
There is a price-preserving extension to a CAT$(0)$ spectral space with a second
isometric chart $b:Q\to Y$ agreeing with $a$ on $P$. For every $z\in X$ the
increment
\begin{equation}\label{eq:fixed}
             \inc{\{z\}}{B}
\end{equation}
is constant over the finite sets $b(C)\subseteq B\subset b(Q)$.
\end{lemma}

\begin{proof}
First choose finite sets $T\subseteq S\subseteq X$ with $o\in T$ and
$a(D)\subseteq T\subset a(Q)$. We use the finite selection theorem
\oai{BookPlacement}{\texttt{doubling\_of\_placements}} of \cite{L}. To specify
the specialization unambiguously, here are the three placements fed to that
theorem. Rows represent labels, so coincidences in a column are allowed.
\[
\begin{array}{lccc}
\toprule
 &1&2&3\\
\midrule
 \text{center}&o&o&o\\
 \text{first list }(x\in S)&x&x&o\\
 \text{second list }(v\in T)&v&o&v\\
 \text{auxiliary }(v\in T)&v&o&o\\
\bottomrule
\end{array}
\]
The joint binary label on the center and both lists in column one has the first
list's price, since $T\subseteq S$. This price is positive since $Q$ has
positive diameter. These are the two numerical hypotheses of the selection
theorem. Take its parameter $\lambda=1$ and divide the selected price by two.
Its metric realization, by
\oai{FinitePriceSpace}{\texttt{exists\_metric\_price\_realization}}, has two
properties that we need.
\begin{enumerate}
\item Twice the price of any tensor is at most the sum of its prices in the three columns.
\item Equality holds for tensors private to either list with the center, and for
the joint binary label, which ignores the auxiliary sites.
\end{enumerate}
The private equality preserves \emph{all} prices on each list, since on that
list two placements coincide and one collapses. One can put arbitrarily many
indices at a label by first grouping them. Write $u,v'$ for the two copies of a
point $v\in T$, taking $u$ in the first list. Both copies of $o$ coincide with
the center by the wire bound. Applying the first property to wires shows that
the auxiliary point for $v$ is within $d(o,v)/2$ of each of $o,u,v'$. It is
therefore a common midpoint. In particular, if $v,w\in T$ and $w$ is a midpoint
of $o,v$ in $X$, the two copies of $w$ coincide. To see this, embed the finite
realization in a CAT$(0)$ extension. In each copy the image of $w$ must equal
the auxiliary midpoint by uniqueness. This equality holds already in the finite
realization.

Denote the two images by $S_1,T_2$. The joint equality says
\[
 \D(S_1\cup T_2)=\D(S)+\half\D(T).
\]
For every nonempty $A\subseteq S$, diminishing increments give
\begin{equation}\label{eq:lower}
 \inc{a(D)_2}{A_1}\ \ge\ \half\D(a(D)).
\end{equation}
Indeed $T$ and $a(D)$ have the same price by the flat law, so adding the rest of
$T_2$ once $a(D)_2$ is present has zero cost.

Now index these constructions by all finite $U\subset X$, using
$S=U\cup a(D)\cup\{o\}$ and $T=S\cap a(Q)$. Take the pointed spectral ultralimit
along an ultrafilter containing every tail for inclusion. Each fixed old point
and each fixed chart point is eventually present. Use the center elsewhere. The
representatives are bounded by their old distances to $o$. Every fixed finite
price passes to the limit by the spectral ultralimit construction in \cite{L},
specifically
\oai{SpectralUltralimit/GeodesicExtensionFilter}{\texttt{SpectralUltralimit.tendsto\_price}}.
In particular the first copies give a price-preserving embedding of $X$ and the
second chart $b$ is isometric. For $w\in P$ both $a(w)$ and $a(2w)$ eventually
belong to $T$, so the finite midpoint assertion gives agreement at $w$.
Inequality \eqref{eq:lower} holds in the limit for every fixed nonempty finite
$A\subset X$. Take a CAT$(0)$ extension of this limit.

Now $b(C)=a(C)$, and $\D(b(C))=\D(b(D))/2$ by homogeneity. The increment of
$b(D)$ over $b(C)$ is therefore exactly $\D(b(D))/2$. Adding any old point $z$
to the conditioning set leaves this increment unchanged, by \eqref{eq:lower} and
diminishing increments. Subtracting the two identities gives the equality of
\eqref{eq:fixed} at $b(C)$ and $b(C)\cup b(D)$. For an intermediate set $B$
adjoin $b(D)$ to it. All sites of $B$ are absorbed by $b(D)$ at zero cost, even
in the presence of $z$. Diminishing increments now give the assertion.
\end{proof}

\subsection{Determining the distance to an old point}

We give the comparison argument because the position of $z$ matters. The input
from the tangent calculation for spectral books is stated in the proof. It
applies to an arbitrary point and a flat patch around the point of
differentiation.

\begin{lemma}\label{lem:slope}
Fix $z\in X$. Suppose that $F(v)=d(z,b(v))$ is positive and differentiable at an
interior point $v$ of $Q$ with $\ip{v}{e}>1$. Then
\[
       \nm{\nabla F(v)}=1,\qquad \ip{\nabla F(v)}{e}\ge0 .
\]
\end{lemma}

\begin{proof}
Write $g=\nabla F(v)$, so $\nm g\le1$. Adjoin $b(v+he)$ to the set consisting of
$b(v),z$ and $b(C)$, with $h>0$ small. By Lemma~\ref{lem:margin} the increment
is exactly the one obtained with $z$ omitted. Thus it is computed by
\eqref{eq:widthG}. On the other hand the increment can only increase if the full
conditioning set, including $z$, is first contracted toward $b(v)$ along
segments by a factor $hM$, for fixed $M>0$ and $hM\le1$. Indeed the uncontracted
set absorbs its contracted points at zero cost.

In $E\oplus\R$ put
\[
 A=\{0\}\cup\{(c-v,0):c\in C\},\quad
 B=F(v)\big(-g,\sqrt{1-\nm g^2}\big),\quad u=(e,0).
\]
For a finite set $L$ containing $0$ let $I(L)=W(L\cup\{u\})-W(L)$.
After division by $h$, the increment without $z$ is $I(h^{-1}A)$. The contracted
increment divided by $h$ has tangent limit $I(M(A\cup\{B\}))$. Here one may take
$h=1/(n+1)$ and a nonprincipal ultralimit. This is precisely the application of
\oai{Book/BookTangentMarginal}{\texttt{tendsto\_contractedSites\_widthIncrement}} and
\oai{Book/BookTangentMarginal}{\texttt{blowupDiagonal\_flatApexHull}} in
\cite{L}, with the inner vertices as the finite set and $e$ as the displacement.
The hypotheses are an isometric Euclidean chart around $v$, the distance
gradient at $v$, and the flat price law in the rescaled limit. The last cited
result supplies that law on the hull of the flat and the one extra tangent
direction. In particular the old point need not belong to the original chart.

Let $h\downarrow0$ along the ultrafilter and then $M\to\infty$. This is the
\oai{Book/BookFacetPrice}{facet comparison} of \cite{L}. Use polar coordinates
in \eqref{eq:widthG}, absorbing the constant and the expected Gaussian radius
into the measure of the unit sphere. This is a finite measure giving positive
mass to every nonempty open patch. At a unit vector $G$ the integrand for
$I(tA)$ is
\[
 \left(\ip{G}{u}-t\max_{a\in A}\ip{G}{a}\right)_+ .
\]
It is dominated by $\nm G$ and converges to $\ip{G}{u}_+$ on the cone where all
$\ip{G}{a}\le0$, and to zero elsewhere. On the contracted side there is the
additional condition $\ip{G}{B}\le0$. The normal inequalities for the vertices
in $C$ are equivalent to those for the whole inner cube, by linearity. The
comparison forces this cut to lose no positive integral. For every real $\tau$
the vector $(e,\tau)$ has positive pairing with $u$ and strictly negative
pairing with all nonzero elements of $A$. If its pairing with $B$ were positive,
a whole open patch would be lost. Consequently
\[
             -\ip{e}{g}+\tau\sqrt{1-\nm g^2}\le0\quad(\tau\in\R),
\]
which proves the lemma. See
\oai{Book/BookNormal}{\texttt{unit\_gradient\_of\_outward\_integral}} in~\cite{L}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sheet}]
Use $a(v)=f(v-e)$ in Lemma~\ref{lem:margin}. In this proof let $b_0$ denote the
second chart given by that lemma, and put $b(v)=b_0(v+e)$. This is isometric on
the half-ball and agrees with $f$ on the unit ball of $H$. Work in these
translated coordinates, so the common facet has height zero.

If $r=0$ then $z=f(p)$ and the result follows at once. For $r>0$ put
$F(v)=d(z,b_0(v+e))$ on the translated cube. The CAT$(0)$ inequality implies
that $F$ is convex and $F(v)^2-\nm v^2$ is convex. At a differentiability point
$v$ the latter function has a supporting hyperplane, hence
\begin{equation}\label{eq:support}
 F(w)^2\ge F(v)^2+\nm{w-v}^2+2F(v)\ip{\nabla F(v)}{w-v}.
\end{equation}
Choose differentiability points tending to $p$ from positive height, with $F>0$.
This uses Rademacher's theorem on a Lipschitz extension, as in the
\oai{FacetApproach}{facet approach lemma} of \cite{L}. We detail how the
\oai{FacetIntegral}{squared distance estimate} applies. Since $F$ tends to $r$,
Lemma~\ref{lem:slope} and compactness give a further convergent sequence of
gradients in every subsequence. Each limit $g$ has norm one and $\ip ge\ge0$.

First pass to the limit in the supporting inequality for $F$ itself. This gives
$r+\ip g{w-p}\le F(w)$. For $h\in H$ and $w=p+th$ with $|t|$ small,
\eqref{eq:model} gives $F(w)^2=r^2+t^2\nm h^2$ since $\nm p<1$. Squaring the
support inequality is valid near $t=0$. Thus $t^2(\nm h^2-\ip gh^2)-2rt\ip gh$
has a local minimum at zero. Its derivative there vanishes, so $\ip gh=0$. Hence
$g=e$, and the gradients converge to $e$ by the
\oai{Facet}{subsequence argument} of \cite{L}.

Now pass to the limit in \eqref{eq:support} at $w=q+se$ for the lower bound in
\eqref{eq:distance}. For the upper bound take the path through
$f((sp+rq)/(r+s))$. The crossing point lies in the common facet by convexity.
The two lengths are respectively $r/(r+s)$ and $s/(r+s)$ times
$\sqrt{\nm{p-q}^2+(r+s)^2}$, by \eqref{eq:model} and the isometry of the sheet.
\end{proof}

\subsection{The price of the leg sites}\label{sec:tips}

We use the unit-height case of the shared-ball estimate. We state it
for arbitrary sites with the required half-balls, independently of the
order in which the sheets were added.

\begin{corollary}[Unit tips]\label{cor:unit}
Let $B$ be an isometrically embedded closed Euclidean unit ball of
dimension $q=2h$, $h\ge1$, in a spectral CAT$(0)$ space. Let
$t_1,\ldots,t_N$, $N\ge1$, be sites. For each $j$, assume there is
an isometry from
\[
 \{(w,u)\in\R^q\oplus\R:u\ge0,\ \nm w^2+u^2\le1\}
\]
into the space which restricts to the given embedding at height zero
and sends $(0,1)$ to $t_j$. Then
\[
                   \D(\{t_1,\ldots,t_N\})\le 3\sqrt{2h}+N\,2^{-h}.
\]
\end{corollary}
\begin{proof}
Pay for a finite net $A$ of $B$ containing the origin, then bound
each additional increment using the same conditioning set $A$.
By monotonicity and diminishing increments,
\[
 \D(\{t_1,\ldots,t_N\})\le \D(A)+\sum_{j=1}^N\inc{\{t_j\}}{A}.
\]
Each term can be evaluated in its own Euclidean chart. Let $G$ be a
standard Gaussian in $\R^q$, let $g$ be an independent standard normal
and write $H_A=\max_{w\in A}\ip Gw$ in the original coordinates.
By \eqref{eq:widthG} the right side is
$\sqrt{2\pi}(\E H_A+N\E(g-H_A)_+)$.
As the mesh tends to zero, $H_A\to\nm G$ pointwise, with
$0\le H_A\le\nm G$ and $(g-H_A)_+\le |g|$.
Dominated convergence gives the same bound with $H_A$ replaced
by $\nm G$. This is the net argument of
\oai{SpinePageWidth}{\texttt{diagonal\_le\_spineBall\_of\_meanWidth}}
in \cite{L}.

By Cauchy--Schwarz, $\E\nm G\le\sqrt q$. For $a\ge0$,
\[
 \sqrt{2\pi}\,\E(g-a)_+
   =e^{-a^2/2}-a\sqrt{2\pi}\Pr(g>a)\le e^{-a^2/2}.
\]
Condition on $G$ and take $a=\nm G$. Independence of its coordinates
gives $\E e^{-\nm G^2/2}=2^{-q/2}$ by a one-dimensional Gaussian
integral in each coordinate. This drops the same nonnegative tail term
as the radial formula \oai{StudentHeight}{\texttt{spineHinge\_eq}}
of \cite{L}. Since $\sqrt{2\pi}<3$, the result follows.
\end{proof}

\section{Guide to the formal proofs}\label{app:lean}

The two main theorems have Lean 4 proofs in \cite{code}. The links
below point to the corresponding source files at a fixed revision.
For Theorem~\ref{th:zero} the formalization takes the direct route of
Section~\ref{sec:piv}. The argument through Andrews in
Section~\ref{sec:andrews} is a separate mathematical proof. The two
Lean projects do not formalize that alternative or assume it as an axiom.

\subsection{Arithmetic size}

In the \texttt{SingleSolve} namespace, \texttt{Correct} is the identity
obtained by multiplying one coordinate by the generic determinant.
The lemmas \ssfile{Exponent}{\texttt{system\_iff} and
\texttt{correct\_iff\_inverse}} identify the solution. A field-uniform
wire is a family of rational functions indexed by fields. The inductive
predicate \ssfile{Across}{\texttt{Together}} makes the gate choices
common to the family.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Selected declarations in \texttt{SingleSolve}\\
\midrule
Universal ring and upper bound & \ssfile{Uniform}{\texttt{uniform\_upper}, \texttt{specialize}}\\
Diagonal and pivot arguments & \ssfile{Orbit}{\texttt{pole}}, \ssfile{Flag}{\texttt{flag}}, \ssfile{Block}{\texttt{test\_ldu}}\\
Border rank and size & \ssfile{Lower}{\texttt{solve\_border}, \texttt{solve\_lower}}\\
Characteristic zero & \ssfile{Exponent}{\texttt{solve\_exponent}, \texttt{coordinate\_exponent}}\\
Field-uniform solution & \ssfile{Across}{\texttt{all\_fields\_exponent}}\\
Field-uniform coordinate & \ssfile{Across}{\texttt{all\_fields\_coordinate\_exponent}}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Multiplication and division count}

In \texttt{PrimeBounds}, the \pbfile{Program}{program} retains all earlier
values. The free coefficients are identified by
\pbfile{Statements}{\texttt{Circuit.still\_iff\_partials}}.
The geometry applies over the extension field containing the inputs
and the generic frame. The proof of
\repo{lean/prime-bounds/PrimeBounds.lean}{\texttt{euclidean}}
supplies flats in the required dimensions using
\texttt{OAI.Hierarchy.prime\_flats} and the transfer to all fields
in \cite{L}.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Selected declarations in \texttt{PrimeBounds}\\
\midrule
Generic frame and product & \pbfile{Compression}{\texttt{Solve.Flag.compress}}, \pbfile{Readout}{\texttt{Solve.Chain.result}}\\
Order and collection & \pbfile{Menu}{\texttt{Path.policy}}, \pbfile{Network}{\texttt{Solve.Weighted.collect}}\\
Circuit reduction & \pbfile{WordBound}{\texttt{Path.word\_bound}}\\
Sheet and shared label & \pbfile{Statements}{\texttt{relative\_sheet}, \texttt{unit\_tip\_price}}\\
Price estimate & \pbfile{AllCuts}{\texttt{Path.margins}}, \repo{lean/prime-bounds/PrimeBounds.lean}{\texttt{word\_cost}}\\
Finite size bound & \repo{lean/prime-bounds/PrimeBounds.lean}{\texttt{solve\_finite}}\\
Theorem~\ref{th:main} & \repo{lean/prime-bounds/PrimeBounds.lean}{\texttt{single\_coordinate}, \texttt{dense\_solve}, \texttt{superquadratic}}\\
\bottomrule
\end{tabular}
\end{center}
Here \texttt{Solve} abbreviates \texttt{Circuit.Solve}. The
\repo{lean/prime-bounds/PROOFS.md}{detailed proof guide} uses the section
numbers of the separate manuscripts \cite{earlier}.

\paragraph{Provenance.}
This paper combines and revises the two solve manuscripts and the
part of the sheet construction needed here \cite{earlier}.
OpenAI Codex was used to develop the arguments, write and check the
Lean proofs, and prepare the exposition. The formal checks concern the
Lean statements. The comparison with the prose is a separate review.

\pdfbookmark[1]{References}{bib}

\end{document}